\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{mathtools,amssymb,microtype,lmodern}
\usepackage{enumitem,needspace,setspace,etoolbox}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\AtBeginDocument{{\fontencoding{OT1}\footnotesize\selectfont}}
\hypersetup{pdftitle={On a conjecture of Malle and Navarro}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\allowdisplaybreaks

\renewcommand{\leq}{\leqslant}

\renewcommand{\geq}{\geqslant}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\F}{\mathcal{F}}

\title{On a conjecture of Malle and Navarro}
\date{}
\begin{document}
\begin{abstract}
Let $p$ be a prime and let $B$ be a $p$-block of a finite group with defect group $D$. A conjecture of Malle and Navarro predicts two upper bounds for the number of irreducible characters in $B$. The first is the number of irreducible characters of height zero in $B$ multiplied by the number of conjugacy classes of the derived subgroup of $D$. The second is the number of irreducible Brauer characters in $B$ multiplied by the number of conjugacy classes of $D$. This preprint discusses examples of blocks of finite solvable groups for which these bounds are exceeded. The examples concern the first bound for every prime $p$, and both bounds for $p=2$. The corresponding conjecture for saturated fusion systems is also considered.
\end{abstract}
\maketitle

\section{Introduction}

Let $p$ be a prime and let $B$ be a $p$-block of a finite group with defect group $D$. We write $k(B)$, $k_0(B)$ and $\ell(B)$ for the numbers of irreducible characters, of irreducible characters of height zero and of irreducible Brauer characters in $B$, respectively. The number of conjugacy classes of a finite group $X$ is denoted by $k(X)$, and $X'$ is the derived subgroup of $X$. Malle and Navarro \cite[Section~1]{MalleNavarro} proved two inequalities between these numbers for blocks with a normal defect group and asked whether similar inequalities hold for all blocks. Malle \cite[Section~1]{Malle} stated them as the following conjecture.

\begin{conjecture}[Malle--Navarro]\label{conj:MN}
Let $p$ be a prime and let $B$ be a $p$-block of a finite group with defect group $D$. Then
\[
k(B)\leq k_0(B)\,k(D')\qquad\text{and}\qquad k(B)\leq\ell(B)\,k(D).
\]
\end{conjecture}

The first inequality is related to Brauer's $k(B)$-conjecture, which asserts that $k(B)\leq|D|$. As explained in \cite[Section~1]{Malle}, if the Alperin--McKay conjecture holds for $B$, then $k_0(B)\leq|D:D'|$ by the $k(GV)$-theorem. The first inequality then implies that $k(B)\leq|D:D'|\,k(D')$, and this bound is strictly less than $|D|$ if $D'$ is nonabelian. Malle and Navarro \cite[Section~1]{MalleNavarro} proved Conjecture~\ref{conj:MN} for the blocks of the symmetric groups. Malle \cite[Section~1]{Malle} showed that for $p\geq5$ no block of a quasi-simple group is a minimal counterexample in the sense defined there. Brenner \cite{Brenner} proved the conjecture for the $2$-blocks of general linear and unitary groups over finite fields of odd order. On the other hand, Malle and Navarro \cite[Section~1]{MalleNavarro} remarked that the inequalities might be too optimistic for $p$-solvable groups, and Navarro \cite[Section~2]{Navarro23} posed them as problems for these groups. For every prime $p$, this preprint gives examples of $p$-blocks of finite solvable groups for which the first inequality does not hold. For $p=2$, it also gives examples for which neither inequality holds.

\begin{theorem}\label{thm:first}
Let $p$ be a prime and let $c$ be a positive real number. Then there exists a finite solvable group $G$ such that $O_{p'}(G)=1$, the group $G$ has only one $p$-block $B$, and
\[
k(B)>c\,k_0(B)\,k(D'),
\]
where $D$ is a Sylow $p$-subgroup of $G$. If $p=2$ and $c=1$, then $G$ can be chosen as the wreath product $\SL_2(3)^7\wr C_2$, where $\SL_2(3)^7$ is the direct product of seven copies of $\SL_2(3)$ and $C_2$ is a group of order~$2$.
\end{theorem}

By Remark~\ref{rem:second}, the blocks that we construct in the proof of Theorem~\ref{thm:first} satisfy the second inequality of Conjecture~\ref{conj:MN}. For $p=2$, a different construction gives blocks for which neither inequality holds.

\begin{theorem}\label{thm:both}
Let $c$ be a positive real number. Then there exists a finite solvable group $G$ such that $O_{2'}(G)=1$, the group $G$ has only one $2$-block $B$, and
\[
k(B)>c\,k_0(B)\,k(D')\qquad\text{and}\qquad k(B)>c\,\ell(B)\,k(D),
\]
where $D$ is a Sylow $2$-subgroup of $G$. If $c=1$, then $G$ can be chosen of order $2^{351}\cdot3^{32}$.
\end{theorem}

The groups in Theorem~\ref{thm:both} are direct products of iterated wreath products. In Section~\ref{sec:both} we start with a group $G_0$ of order $3072$ and a Sylow $2$-subgroup $D_0$ of $G_0$. We have $k(G_0)=233$ and $k(D_0)=169$, and $G_0$ has two conjugacy classes of elements of odd order. For $0\leq j\leq4$ let $G_{j+1}=G_j\wr C_2$ and $D_{j+1}=D_j\wr C_2$. In each step the quotient $k(G_j)/k(D_j)$ is approximately squared, whereas the number $l$ of conjugacy classes of $G_j$ consisting of elements of odd order is replaced by $l(l+1)/2$. We obtain $k(G_5)/k(D_5)>26801$, but $G_5$ has only $26796$ conjugacy classes of elements of odd order. Therefore the second inequality does not hold for the only $2$-block of $G_5$. The first inequality does not hold for this block either, because $G_5$ has only $2^8$ irreducible characters of odd degree and $k(D_5')<25\,k(D_5)$. For larger $c$ we take direct products of copies of $G_5$.

Theorems~\ref{thm:first} and~\ref{thm:both} are also related to three problems of Navarro. Let $G$ be a finite $p$-solvable group such that $O_{p'}(G)=1$ and let $D$ be a Sylow $p$-subgroup of $G$. By Lemma~\ref{lem:oneblock}, the group $G$ has only one $p$-block $B$, we have $k(B)=k(G)$ and $k_0(B)=k(N_G(D)/D')$, and $\ell(B)$ is the number of conjugacy classes of $p'$-elements of $G$. Therefore the first inequality of Conjecture~\ref{conj:MN} for $B$ is the inequality in \cite[Problem~2.4]{Navarro23}, and the second one is the inequality in \cite[Problem~2.3]{Navarro23}. For $c\geq1$, the groups in Theorem~\ref{thm:first} do not satisfy the inequality in \cite[Problem~2.4]{Navarro23}, and the groups in Theorem~\ref{thm:both} do not satisfy the inequality in \cite[Problem~2.3]{Navarro23} for $p=2$. For $O_{p'}(G)=1$ the inequalities in \cite[Problems~2.2 and~2.3]{Navarro23} coincide. Navarro \cite[p.~178]{Navarro23} also reported having found no example with $k(G)>\ell(B)\,k_p(G)$, where $k_p(G)$ is the number of conjugacy classes of $p$-elements of $G$. For $p=2$ we give such an example of order $1536$ in Remark~\ref{rem:pelements}.

Kessar, Linckelmann, Lynd and Semeraro \cite{KLLS} formulated several conjectures for saturated fusion systems that are motivated by conjectures in block theory. Let $\F$ be a saturated fusion system on a finite $p$-group $S$ of order $p^d$ and let $\alpha=(\alpha_Q)$ be an $\F$-compatible family in the sense of \cite[Definition~4.1]{KLLS}. The family $\alpha$ consists of classes $\alpha_Q\in H^2(\Out_{\F}(Q),\kappa^\times)$, where $Q$ runs over the $\F$-centric subgroups of $S$ and $\kappa$ is an algebraically closed field of characteristic $p$. In \cite[Sections~1 and~2]{KLLS} the authors define numbers $\mathbf{k}(\F,\alpha)$, $\mathbf{m}(\F,\alpha,d)$ and $\mathbf{w}(\F,\alpha)$. Suppose that $B$ is a $p$-block of a finite group with defect group $S$, fusion system $\F$ and family $\alpha$ of K\"ulshammer--Puig classes. Then, as explained in \cite[Sections~1 and~2]{KLLS}, Alperin's weight conjecture and Robinson's ordinary weight conjecture predict that $\mathbf{k}(\F,\alpha)$, $\mathbf{m}(\F,\alpha,d)$ and $\mathbf{w}(\F,\alpha)$ are equal to $k(B)$, $k_0(B)$ and $\ell(B)$, respectively. The analogue of Conjecture~\ref{conj:MN} in \cite[Conjecture~2.10]{KLLS} states that
\begin{equation}\label{eq:fusion}
\mathbf{k}(\F,\alpha)\leq\mathbf{m}(\F,\alpha,d)\,k(S')\qquad\text{and}\qquad
\mathbf{k}(\F,\alpha)\leq\mathbf{w}(\F,\alpha)\,k(S).
\end{equation}

\begin{corollary}\label{cor:fusion}
Let $p$ be a prime, let $G$ be a finite $p$-solvable group such that $O_{p'}(G)=1$ and let $D$ be a Sylow $p$-subgroup of $G$ of order $p^d$. Let $B$ be the only $p$-block of $G$ and let $\F$ be the fusion system of $G$ on $D$. Let $\alpha=(\alpha_Q)$ be the $\F$-compatible family in which the class $\alpha_Q$ is trivial for every $\F$-centric subgroup $Q$ of $D$. Then
\[
\mathbf{k}(\F,\alpha)=k(B),\qquad \mathbf{m}(\F,\alpha,d)=k_0(B)\qquad\text{and}\qquad\mathbf{w}(\F,\alpha)=\ell(B).
\]
In particular, each of the two inequalities in \eqref{eq:fusion} holds for $\F$ and $\alpha$ if and only if the corresponding inequality of Conjecture~\ref{conj:MN} holds for $B$.
\end{corollary}

By Theorem~\ref{thm:first} and Corollary~\ref{cor:fusion}, for every prime $p$ there exist a saturated fusion system $\F$ on a finite $p$-group and an $\F$-compatible family $\alpha$ for which the first inequality in \eqref{eq:fusion} does not hold. By Theorem~\ref{thm:both} and Corollary~\ref{cor:fusion}, for $p=2$ there exist $\F$ and $\alpha$ for which neither inequality holds.

\section{Wreath products}

Let $p$ be a prime. For a finite group $X$ let $\Irr(X)$ be the set of irreducible characters of $X$. We write $k_0(X)$ for the number of irreducible characters of $X$ of degree not divisible by $p$ and $\ell(X)$ for the number of conjugacy classes of $X$ consisting of elements of order not divisible by $p$. We denote by $X^p$ the direct product of $p$ copies of $X$. The wreath product $X\wr C_p$ is the semidirect product of $X^p$ with a group $\langle\sigma\rangle$ of order $p$, where $\sigma$ permutes the $p$ factors cyclically.

\begin{lemma}\label{lem:oneblock}
Let $p$ be a prime, let $G$ be a finite $p$-solvable group such that $O_{p'}(G)=1$ and let $D$ be a Sylow $p$-subgroup of $G$. Then $G$ has only one $p$-block $B$, and $D$ is a defect group of $B$. Moreover, $k(B)=k(G)$, $\ell(B)=\ell(G)$ and $k_0(B)=k_0(G)=k(N_G(D)/D')$.
\end{lemma}

\begin{proof}
By Fong's theorem \cite[Theorem~10.20]{Navarro98}, there is only one $p$-block $B$ of $G$, and $D$ is a defect group of $B$. Therefore $k(B)=k(G)$, and an irreducible character of $G$ has height zero if and only if its degree is not divisible by $p$. This gives $k_0(B)=k_0(G)$. Since the number of irreducible Brauer characters of $G$ is the number of conjugacy classes of $p'$-elements of $G$, we also have $\ell(B)=\ell(G)$.

The Alperin--McKay conjecture holds for $p$-solvable groups by \cite[Section~3]{OkuyamaWajima}, and it implies the McKay conjecture for these groups. Therefore $k_0(G)$ is the number of irreducible characters of $N_G(D)$ of degree not divisible by $p$. By Clifford's theorem, the irreducible constituents of the restriction of such a character to $D$ have the same degree. This degree is a power of $p$ and divides the degree of the character. Therefore the constituents are linear, and $D'$ is contained in the kernel of the character. Conversely, $D/D'$ is an abelian normal Sylow $p$-subgroup of $N_G(D)/D'$. By It\^o's theorem, the degrees of the irreducible characters of this quotient are not divisible by $p$. This proves $k_0(G)=k(N_G(D)/D')$.
\end{proof}

\begin{lemma}\label{lem:index}
Let $p$ be a prime, let $G$ be a finite group and let $N$ be a normal subgroup of $G$ of index $p$. Let $a$ be the number of $G$-invariant irreducible characters of $N$ and let $a_0$ be the number of those that have degree not divisible by $p$. Then
\[
k(G)=\frac{k(N)+(p^2-1)\,a}{p}\qquad\text{and}\qquad k_0(G)=p\,a_0.
\]
\end{lemma}

\begin{proof}
Every $G$-invariant irreducible character of $N$ has exactly $p$ extensions to $G$, because $G/N$ is cyclic of order $p$. The other $k(N)-a$ irreducible characters of $N$ form $(k(N)-a)/p$ orbits under $G$. The $p$ characters in such an orbit induce the same irreducible character of $G$, and its degree is divisible by $p$. By Clifford theory, every irreducible character of $G$ is obtained exactly once in this way. Therefore $k(G)=p\,a+(k(N)-a)/p$ and $k_0(G)=p\,a_0$.
\end{proof}

\begin{lemma}\label{lem:wreath}
Let $p$ be a prime, let $X$ be a finite group, let $S$ be a Sylow $p$-subgroup of $X$, let $G=X\wr C_p$ and let $D=S\wr C_p$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have
\[
k(G)=\frac{k(X)^p+(p^2-1)\,k(X)}{p},\qquad k_0(G)=p\,k_0(X)\qquad\text{and}\qquad
\ell(G)=\frac{\ell(X)^p+(p-1)\,\ell(X)}{p}.
\]
\item $D$ is a Sylow $p$-subgroup of $G$, and $k(D')\leq k(S')\,k(S)^{p-1}$.
\item If $X$ is solvable and $O_{p'}(X)=1$, then $G$ is solvable and $O_{p'}(G)=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The irreducible characters of $X^p$ are the products $\chi_1\times\cdots\times\chi_p$ with $\chi_1,\ldots,\chi_p\in\Irr(X)$, and such a product is invariant under $\sigma$ if and only if $\chi_1=\cdots=\chi_p$. By Lemma~\ref{lem:index} with $N=X^p$, $a=k(X)$ and $a_0=k_0(X)$, we obtain the first two formulas in (i). All elements of $G$ of order not divisible by $p$ lie in $X^p$. Their conjugacy classes in $X^p$ correspond to the $p$-tuples of conjugacy classes of $X$ consisting of elements of order not divisible by $p$, and $\sigma$ permutes the entries of these $p$-tuples cyclically. Therefore $\ell(G)$ is the number of orbits of $\langle\sigma\rangle$ on these $p$-tuples. Exactly $\ell(X)$ of the $p$-tuples are fixed by $\sigma$, and the others form $(\ell(X)^p-\ell(X))/p$ orbits of length $p$. This proves (i).

Since the index $|G:D|=|X:S|^p$ is not divisible by $p$, the group $D$ is a Sylow $p$-subgroup of $G$. The homomorphism from $S^p$ onto $S/S'$ that maps $(x_1,\ldots,x_p)$ to $x_1\cdots x_pS'$ is invariant under $\sigma$, because $S/S'$ is abelian. It therefore extends to a homomorphism from $D$ onto $S/S'$ that maps $\sigma$ to $1$, and $D'$ is contained in the kernel of this homomorphism. We also have $D'\leq S^p$, because $D/S^p$ is cyclic. Let $\rho$ be the restriction to $D'$ of the projection from $S^p$ onto the product of the last $p-1$ factors. The kernel of $\rho$ is $S'\times1\times\cdots\times1$, because $(S')^p\leq D'$ and $x_1\cdots x_p\in S'$ for all $(x_1,\ldots,x_p)\in D'$. Let $y\in S$ and let $2\leq i\leq p$. A power of $\sigma$ conjugates $(y,1,\ldots,1)$ to the element $y_i$ of $S^p$ with $i$th entry $y$ and all other entries $1$. Therefore $(y^{-1},1,\ldots,1)\,y_i$ is a commutator and lies in $D'$. The images of these commutators under $\rho$ generate $S^{p-1}$, and $\rho$ is therefore surjective. By \cite[Lemma~1]{Nagao}, it follows that $k(D')\leq k(\ker\rho)\,k(S^{p-1})=k(S')\,k(S)^{p-1}$. This proves (ii).

Suppose that $X$ is solvable and $O_{p'}(X)=1$. Then $G$ is solvable. Since $|G:X^p|=p$, the group $O_{p'}(G)$ is contained in $O_{p'}(X^p)=O_{p'}(X)^p=1$. This proves (iii).
\end{proof}

\section{The first inequality}

For every prime $p$ we use the group $X$ in the following lemma to prove Theorem~\ref{thm:first}.

\begin{lemma}\label{lem:X}
Let $p$ be a prime, let $K$ be the field with $p^2$ elements, let $F$ be its subfield with $p$ elements, let $\Tr\colon K\to F$ be the trace map and let $\varepsilon\in K\setminus F$. Let $S$ be the set $K\times F$ with the multiplication
\[
(v,a)(w,b)=\bigl(v+w,\,a+b+\Tr(\varepsilon vw^p)\bigr)
\]
for $v,w\in K$ and $a,b\in F$. Let $C$ be the subgroup of $K^\times$ of order $p+1$ and let $X$ be the semidirect product of $S$ with $C$, where $\zeta\in C$ maps $(v,a)\in S$ to $(\zeta v,a)$. Then $X$ is a solvable group, $S$ is a Sylow $p$-subgroup of $X$, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $O_{p'}(X)=1$, $k(S)=p^2+p-1$ and $k(S')=p$.
\item $k(X)=p^2+2p-1$, $k_0(X)=2p$ and $\ell(X)=p+1$.
\item If $p=2$, then $X\cong\SL_2(3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The map from $K\times K$ to $F$ that sends $(v,w)$ to $\Tr(\varepsilon vw^p)$ is $F$-bilinear. Therefore $S$ is a group of order $p^3$ with the central subgroup $Z=\{0\}\times F$, and $S/Z$ is isomorphic to the additive group of $K$. For $v\in K\setminus F$ we have
\[
\Tr(\varepsilon v)-\Tr(\varepsilon v^p)=\varepsilon v+\varepsilon^pv^p-\varepsilon v^p-\varepsilon^pv=(\varepsilon-\varepsilon^p)(v-v^p)\neq0.
\]
Therefore the elements $(v,0)$ and $(1,0)$ of $S$ do not commute. It follows that $S$ is nonabelian and that $S'=Z(S)=Z$. The group $S$ has $p^2$ linear characters. The other irreducible characters of $S$ have degree $p$, because their degrees are powers of $p$ and the sum of the squares of all degrees is $p^3$. It also follows that there are exactly $p-1$ of them. Since $S'=Z$, every nontrivial linear character of $Z$ lies under an irreducible character of $S$ of degree $p$. Therefore exactly one irreducible character of $S$ lies over each of the $p-1$ nontrivial linear characters of $Z$. In particular, $k(S)=p^2+p-1$ and $k(S')=p$.

For $\zeta\in C$ we have $\zeta^{p+1}=1$ and $\Tr(\varepsilon(\zeta v)(\zeta w)^p)=\Tr(\varepsilon vw^p)$ for all $v,w\in K$. Therefore $C$ acts on $S$ by automorphisms that centralise $Z$. The group $X$ is solvable of order $p^3(p+1)$, and $S$ is a normal Sylow $p$-subgroup of $X$. Since $C$ acts faithfully on $S/Z$, we have $C_X(S)\leq S$. The normal subgroups $O_{p'}(X)$ and $S$ centralise each other, which implies that $O_{p'}(X)=1$. This completes the proof of (i).

Let $1\neq\zeta\in C$. Since $\zeta-1\in K^\times$, every element of $K$ has the form $\zeta v-v$ with $v\in K$. It follows that $\zeta$ fixes no nontrivial linear character of $S$. Therefore the $p^2-1$ nontrivial linear characters of $S$ form $p-1$ orbits of length $p+1$ under $C$. By Clifford theory, $X$ has exactly $p+1$ irreducible characters over the trivial character of $S$, and these characters of $X$ are linear. Moreover, $X$ has exactly $p-1$ irreducible characters over nontrivial linear characters of $S$, and these characters of $X$ have degree $p+1$. The $p-1$ irreducible characters of $S$ of degree $p$ are invariant in $X$, because $C$ centralises $Z$. As $X/S$ is cyclic of order $p+1$, each of them extends to $X$, and by Gallagher's theorem $X$ has exactly $p+1$ irreducible characters over it, all of degree $p$. This gives $k_0(X)=2p$ and $k(X)=2p+(p-1)(p+1)$. The normal $p$-subgroup $S$ is contained in the kernel of every irreducible Brauer character of $X$, and we obtain $\ell(X)=\ell(X/S)=p+1$. This proves (ii).

If $p=2$, then $S$ is a nonabelian group of order $8$ with an automorphism of order $3$. Therefore $S$ is a quaternion group, and $X$ is isomorphic to $\SL_2(3)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:first}]
Let $X$ and $S$ be the groups in Lemma~\ref{lem:X}, let $m$ be a positive integer and let $X^m$ and $S^m$ be the direct products of $m$ copies of $X$ and $S$. Let $G=X^m\wr C_p$ and $D=S^m\wr C_p$. By Lemma~\ref{lem:X}, we have
\[
k(X^m)=(p^2+2p-1)^m,\quad k_0(X^m)=(2p)^m,\quad k(S^m)=(p^2+p-1)^m,\quad k((S^m)')=p^m.
\]
By Lemmas~\ref{lem:oneblock}, \ref{lem:wreath} and~\ref{lem:X}, the group $G$ is solvable, $O_{p'}(G)=1$, $D$ is a Sylow $p$-subgroup of $G$, and $G$ has only one $p$-block $B$. Moreover,
\[
k(B)>\frac{(p^2+2p-1)^{pm}}{p},\qquad k_0(B)=p\,(2p)^m\qquad\text{and}\qquad k(D')\leq p^m(p^2+p-1)^{(p-1)m}.
\]
Therefore
\[
\frac{k(B)}{k_0(B)\,k(D')}>\frac{r^m}{p^2},\qquad\text{where}\qquad r=\frac{(p^2+2p-1)^p}{2p^2(p^2+p-1)^{p-1}}.
\]
By Bernoulli's inequality, we have
\[
r=\frac{p^2+p-1}{2p^2}\Bigl(1+\frac{p}{p^2+p-1}\Bigr)^p\geq\frac{p^2+p-1}{2p^2}\Bigl(1+\frac{p^2}{p^2+p-1}\Bigr)=1+\frac{p-1}{2p^2}>1.
\]
It follows that $r^m/p^2>c$ if $m$ is sufficiently large. If $p=2$, then $X\cong\SL_2(3)$ and $r=49/40$. Since $(49/40)^7>4$, we can choose $m=7$ for $p=2$ and $c=1$.
\end{proof}

\begin{remark}\label{rem:second}
Let $p$, $m$, $B$ and $D$ be as in the proof of Theorem~\ref{thm:first}. Then $B$ satisfies the second inequality of Conjecture~\ref{conj:MN}. To prove this, let $x=(p^2+2p-1)^m$. By Lemmas~\ref{lem:oneblock}, \ref{lem:wreath}(i) and~\ref{lem:X}, we have
\[
k(B)=\frac{x^p+(p^2-1)\,x}{p},\qquad \ell(B)>\frac{(p+1)^{pm}}{p}\qquad\text{and}\qquad k(D)>\frac{(p^2+p-1)^{pm}}{p}.
\]
Since $p+1<x^{p-1}$, we obtain $k(B)<x^p$. As $(p+1)(p^2+p-1)=p(p^2+2p-1)+p-1>p(p^2+2p-1)$, it follows that $\ell(B)\,k(D)>p^{pm-2}\,x^p>k(B)$.
\end{remark}

\section{Both inequalities}\label{sec:both}

In this section we use the notation $k_0(X)$ and $\ell(X)$ for the prime $2$. The groups in Theorem~\ref{thm:both} are constructed from the group $G_0$ in the following lemma with $n=6$.

\begin{lemma}\label{lem:start}
Let $n\geq2$ be an integer, let $E$ be a dihedral group of order $2^{n+1}$ and let $A$ be the cyclic subgroup of $E$ of order $2^n$. Let $G_0$ be the group of all $(x,y)\in E\times\GL_2(3)$ such that $x\in A$ if and only if $y\in\SL_2(3)$, and let $D_0$ be a Sylow $2$-subgroup of $G_0$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G_0$ is solvable of order $2^{n+4}\cdot3$, and $O_{2'}(G_0)=1$.
\item $k(G_0)=7\cdot2^{n-1}+9$ and $k(D_0)=5\cdot2^{n-1}+9$.
\item $k_0(G_0)=8$, $\ell(G_0)=2$ and $k(D_0')\leq2^{n+1}$.
\item $G_0$ has exactly $3\cdot2^{n-1}+9$ conjugacy classes of $2$-elements.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $H=\SL_2(3)$ and let $Q$ be a Sylow $2$-subgroup of $H$. By Lemma~\ref{lem:X} and its proof, $Q$ is a normal quaternion subgroup of $H$ of order $8$, and an element of $H$ of order $3$ fixes no nonidentity element of $Q/Z(Q)$. Let
\[
u=\begin{pmatrix}1&1\\0&1\end{pmatrix}\in H\qquad\text{and}\qquad t=\begin{pmatrix}1&0\\0&-1\end{pmatrix}\in\GL_2(3).
\]
Then $u$ has order $3$, $H=Q\langle u\rangle$ and $t^{-1}ut=u^{-1}$. Let $N=A\times H$ and $P=A\times Q$, let $b\in E\setminus A$ and let $g=(b,t)$. Since $t\notin H$, we have $g\in G_0\setminus N$, and $g$ has order $2$. The group $N$ has index $2$ in $G_0$. Therefore $G_0=N\langle g\rangle$ is a solvable group of order $2^{n+4}\cdot3$, and $O_{2'}(G_0)\leq O_{2'}(N)=1$. This proves~(i). The group $P$ is normal in $G_0$, and $g$ acts on the group $N/P$ of order $3$ by inversion. We may assume that $D_0=P\langle g\rangle$.

We count the conjugacy classes of $H$ and of $Q$ that are fixed by $t$. By Lemma~\ref{lem:X}, $H$ has $7$ conjugacy classes. The three noncentral conjugacy classes of $Q$ are the nontrivial cosets of $Z(Q)$ in $Q$, and they are permuted cyclically by $u$. Therefore $Q$ is the union of three conjugacy classes of $H$, and these are fixed by $t$. The other $4$ conjugacy classes of $H$ are not fixed by $t$, because $t$ interchanges the two nontrivial cosets of $Q$ in $H$. The group $Q$ has $5$ conjugacy classes, and $t$ fixes the two central ones. As $t^{-1}ut=u^{-1}$, the permutation of the three noncentral conjugacy classes of $Q$ induced by $t$ is a transposition. It follows that $t$ fixes exactly $3$ conjugacy classes of $H$ and exactly $3$ conjugacy classes of $Q$. By Brauer's permutation lemma, $t$ fixes exactly $3$ irreducible characters of $H$ and exactly $3$ irreducible characters of $Q$.

In both cases exactly $2$ of these characters have odd degree. For $Q$ this holds because the only nonlinear irreducible character of $Q$ has degree $2$ and is fixed by $t$. By the proof of Lemma~\ref{lem:X}, the irreducible characters of $H$ of odd degree are three linear characters and one character of degree $3$. The trivial character and the character of degree $3$ are fixed by $t$, and the other two linear characters are interchanged by $t$, because $t$ acts on $H/Q$ by inversion.

Since $b$ acts on $A$ by inversion, it fixes exactly $2$ irreducible characters of $A$. Consequently, $6$ irreducible characters of $N$ are $G_0$-invariant and $6$ irreducible characters of $P$ are $D_0$-invariant, and in both cases $4$ of these have odd degree. By Lemma~\ref{lem:index}, we obtain $k(G_0)=(7\cdot2^n+18)/2$, $k(D_0)=(5\cdot2^n+18)/2$ and $k_0(G_0)=k_0(D_0)=8$. This proves~(ii). Since $D_0$ is a $2$-group, we have $|D_0:D_0'|=k_0(D_0)=8$ and $k(D_0')\leq|D_0'|=2^{n+1}$.

The elements of odd order of $G_0$ lie in $N$ and are therefore the elements $(1,y)$, where $y\in H$ has order $1$ or $3$. By Sylow's theorem, every element of order $3$ of $H$ is conjugate in $H$ to $u$ or $u^{-1}$, and $g$ conjugates $(1,u)$ to $(1,u^{-1})$. This implies that $\ell(G_0)=2$ and completes the proof of~(iii).

Since $g$ acts on $N/P$ by inversion, the square of every element of $G_0$ outside $N$ lies in $P$. Therefore the elements of $G_0$ outside $N$ are $2$-elements. The elements of $N$ outside $P$ are not $2$-elements. They form $4\cdot2^n$ conjugacy classes of $N$, and $g$ fixes none of these classes, because it interchanges the two nontrivial cosets of $P$ in $N$. Therefore $G_0$ has exactly $2^{n+1}$ conjugacy classes of elements that are not $2$-elements. By (ii), the number of conjugacy classes of $2$-elements of $G_0$ is $7\cdot2^{n-1}+9-2^{n+1}=3\cdot2^{n-1}+9$. This proves~(iv).
\end{proof}

\begin{remark}\label{rem:pelements}
Let $n\geq5$ and let $G_0$ be the group in Lemma~\ref{lem:start}. Then the product of $\ell(G_0)$ and the number of conjugacy classes of $2$-elements of $G_0$ is $2(3\cdot2^{n-1}+9)$. This product is smaller than $k(G_0)=7\cdot2^{n-1}+9$, because $2^{n-1}>9$. For $n=5$ the group $G_0$ has order $1536$, the product is $114$ and $k(G_0)=121$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:both}]
Let $G_0$ and $D_0$ be the groups in Lemma~\ref{lem:start} for $n=6$. For $0\leq j\leq4$ let $G_{j+1}=G_j\wr C_2$ and $D_{j+1}=D_j\wr C_2$. By Lemmas~\ref{lem:wreath} and~\ref{lem:start}, the group $G_j$ is solvable, $O_{2'}(G_j)=1$, and $D_j$ is a Sylow $2$-subgroup of $G_j$ for $0\leq j\leq5$. Let $f_j=k(G_j)$, $s_j=k(D_j)$, $l_j=\ell(G_j)$, $h_j=k_0(G_j)$ and $u_j=k(D_j')$. We first show that the theorem follows from the inequalities
\begin{equation}\label{eq:both}
f_5>h_5u_5\qquad\text{and}\qquad f_5>l_5s_5.
\end{equation}
Let $r$ be a positive integer, let $G$ be the direct product of $r$ copies of $G_5$ and let $D$ be the direct product of $r$ copies of $D_5$. Then $G$ is solvable, $O_{2'}(G)=1$, and $D$ is a Sylow $2$-subgroup of $G$. The numbers $k(G)$, $k_0(G)$, $\ell(G)$, $k(D)$ and $k(D')$ are the $r$th powers of $f_5$, $h_5$, $l_5$, $s_5$ and $u_5$, respectively. By Lemma~\ref{lem:oneblock}, the group $G$ has only one $2$-block $B$, and
\[
\frac{k(B)}{k_0(B)\,k(D')}=\Bigl(\frac{f_5}{h_5u_5}\Bigr)^r\qquad\text{and}\qquad
\frac{k(B)}{\ell(B)\,k(D)}=\Bigl(\frac{f_5}{l_5s_5}\Bigr)^r.
\]
If \eqref{eq:both} holds, then both quotients are larger than $c$ for sufficiently large $r$, and we can choose $r=1$ for $c=1$. Since $|G_0|=2^{10}\cdot3$ and $|G_{j+1}|=2\,|G_j|^2$ for $0\leq j\leq4$, we have $|G_5|=2^{351}\cdot3^{32}$.

It remains to prove \eqref{eq:both}. By Lemmas~\ref{lem:wreath} and~\ref{lem:start}, we have $f_0=233$, $s_0=169$, $l_0=2$, $h_0=8$, $u_0\leq128$ and
\[
f_{j+1}=\frac{f_j(f_j+3)}{2},\quad s_{j+1}=\frac{s_j(s_j+3)}{2},\quad l_{j+1}=\frac{l_j(l_j+1)}{2},\quad h_{j+1}=2h_j,\quad u_{j+1}\leq u_js_j
\]
for $0\leq j\leq4$. We first bound $h_5u_5$ in terms of $s_5$. For $0\leq j\leq4$ we have $u_{j+1}/s_{j+1}\leq2u_j/(s_j+3)<2u_j/s_j$. Therefore $u_5/s_5<2^5u_0/s_0\leq2^{12}/169<25$. Since $h_5=2^8$, it follows that $h_5u_5<6400\,s_5$.

Next we compare $f_5/s_5$ with $l_5$. Let $t_j=f_j/(s_j+3)$ for $0\leq j\leq5$. For $0\leq j\leq4$ we have
\[
t_{j+1}=\frac{f_j(f_j+3)}{s_j^2+3s_j+6}>\frac{f_j^2}{(s_j+3)^2}=t_j^2.
\]
We have $f_1=27494$, $s_1=14534$ and $t_1=27494/14537>1.8913$. This gives $t_5>t_1^{16}>1.8913^{16}>26801$ and $f_5>t_5s_5>26801\,s_5$. The numbers $l_0,\ldots,l_5$ are $2$, $3$, $6$, $21$, $231$ and $26796$. Therefore $f_5>l_5s_5$, and we also have $f_5>6400\,s_5>h_5u_5$. This proves \eqref{eq:both}.
\end{proof}

\section{Fusion systems}

\begin{proof}[Proof of Corollary~\ref{cor:fusion}]
By Lemma~\ref{lem:oneblock}, $B$ is the principal $p$-block of $G$ and $D$ is a defect group of $B$. It follows from \cite[Section~1]{KLLS} that $\F$ is the fusion system of $B$ on $D$ and that $\alpha$ is the family of K\"ulshammer--Puig classes of $B$. Alperin's weight conjecture holds for the blocks of $p$-solvable groups by a theorem of Okuyama, see \cite[Corollary~1.3(b)]{Barker}. In particular, it holds for the blocks of $C_G(Q)$ for every subgroup $Q$ of $D$. By \cite[Proposition~4.5]{KLLS}, we obtain $\mathbf{w}(\F,\alpha)=\ell(B)$ and $\mathbf{k}(\F,\alpha)=k(B)$.

It remains to determine $\mathbf{m}(\F,\alpha,d)$. Let $T=\Out_{\F}(D)$, which is a $p'$-group. By \cite[Remark~2.6]{KLLS}, only the subgroup $D$ and the trivial chain $(1)$ of subgroups of $T$ contribute to the sum that defines $\mathbf{m}(\F,\alpha,d)$ in \cite[Section~2]{KLLS}. The irreducible characters of $D$ of defect $d$ are the linear characters. Let $\mu$ run over a set of representatives of the $T$-orbits on the linear characters of $D$ and let $T_\mu$ be the stabiliser of $\mu$ in $T$. As in the introduction, let $\kappa$ be an algebraically closed field of characteristic $p$. Since $\alpha_D$ is trivial, $\mathbf{m}(\F,\alpha,d)$ is the sum over $\mu$ of the numbers of isomorphism classes of projective simple $\kappa T_\mu$-modules. As $T_\mu$ is a $p'$-group, all simple $\kappa T_\mu$-modules are projective, and we obtain
\[
\mathbf{m}(\F,\alpha,d)=\sum_{\mu}k(T_\mu).
\]
Since $G$ is $p$-solvable and $O_{p'}(G)=1$, we have $C_G(D)\leq C_G(O_p(G))\leq O_p(G)$ by the Hall--Higman lemma. Therefore $T$ is isomorphic to $N_G(D)/D$. Let $\mu$ be a linear character of $D$ and let $I$ be its stabiliser in $N_G(D)$. By the Schur--Zassenhaus theorem, $D$ has a complement in $I$. Since $\mu$ is invariant under this complement, it extends to a linear character of $I$ whose kernel contains the complement. By Clifford theory and Gallagher's theorem, the number of irreducible characters of $N_G(D)$ over $\mu$ is $k(I/D)=k(T_\mu)$. It follows that $\mathbf{m}(\F,\alpha,d)$ is the number of irreducible characters of $N_G(D)$ over linear characters of $D$. This number is $k(N_G(D)/D')$, and it is equal to $k_0(B)$ by Lemma~\ref{lem:oneblock}. The last statement of the corollary follows from the three equalities.
\end{proof}

\begin{remark}
Kessar, Linckelmann, Lynd and Semeraro \cite[Section~2]{KLLS} also mention the inequalities that are obtained from \eqref{eq:fusion} by replacing $\mathbf{k}(\F,\alpha)$ by one of the numbers $\mathbf{m}(\F,\alpha)$ and $\mathbf{m}^*(\F,\alpha)$ defined in \cite[Section~1]{KLLS}. By \cite[Theorem~1.1]{KLLS}, we have $\mathbf{m}^*(\F,\alpha)=\mathbf{k}(\F,\alpha)$ for all $\F$ and $\alpha$. If $B$, $\F$ and $\alpha$ are as in Corollary~\ref{cor:fusion}, then the ordinary weight conjecture holds for $B$ by a theorem of Robinson \cite[pp.~773--774]{Robinson}, as noted in \cite[p.~8]{KLLS}. Summing over all defects as in \cite[Section~2]{KLLS}, we obtain $\mathbf{m}(\F,\alpha)=k(B)$, and $k(B)=\mathbf{k}(\F,\alpha)$ by Corollary~\ref{cor:fusion}. Therefore, for $c\geq1$, neither variant of the first inequality holds if $B$ is as in Theorem~\ref{thm:first}, and no variant holds if $B$ is as in Theorem~\ref{thm:both}.
\end{remark}

\end{document}